\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=magenta,linkcolor=blue,citecolor=magenta,
  bookmarksnumbered,
  pdftitle={Limited level attraction and eigenstate correlations in random spin chains},
  pdfauthor={Matthew Rosenzweig}]{hyperref}

\ifdefined\pdfmapfile\pdfmapfile{+lm.map}\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\defeq}{\coloneqq}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pr}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\tr}{tr}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\allowdisplaybreaks[2]
\title[Limited level attraction and eigenstate correlations]{Limited level attraction and eigenstate correlations\\ in random spin chains}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense. I directed the work,
and OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and
DMS-2342349. This work was supported in part by a grant of access to
OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University,\newline
Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\urladdr{\url{https://matthewrosenzweigwork-max.github.io/}}
\date{December 28, 2026}

\begin{document}
\begin{abstract}
How rapidly do correlations decay in the eigenstates of a strongly
disordered quantum spin chain? For a class of chains with weak,
exponentially decaying interactions, De Roeck, Hannani, and Huveneers
proved a stretched exponential bound under Imbrie's assumption of
limited level attraction, which controls the probability of anomalously
small spacings between energy levels.

We construct two examples in this class with independent random fields
and interactions of unbounded range. In both, the spectrum is almost
surely simple, yet limited level attraction fails at every exponential
scale, even in the sector of zero magnetization. In the first example, the
Hamiltonian admits a
quasi-local diagonalization. Moreover, absolute connected correlations,
maximized over all eigenstates and averaged over the
disorder, decay exponentially in the length of an interval separating
the observables. In the second, an arbitrarily small perturbation of
the first, every stretched exponential bound fails for translates of
a fixed two-site observable, even upon replacing the maximum by the
average over all eigenstates of zero magnetization.

We also give a quantitative obstruction to quasi-local diagonalization
of the perturbed Hamiltonian in the sense of De Roeck, Hannani, and
Huveneers. In both examples, local spin memory persists for all time, and the net
magnetization transferred across any cut is uniformly bounded.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

One of the questions motivating the study of many-body localization
is whether a disordered quantum system can retain some memory of its
initial state for arbitrarily long times. Consider, for instance, a chain of
spin-$1/2$ particles in a magnetic field in the
$z$-direction. Suppose its values at the sites are independent and uniformly
distributed on $[0,1]$. In the absence of interactions, the
$z$-component of each spin is conserved. Moreover, almost surely every
eigenstate is a product state, so that the connected correlation of
any two observables with disjoint supports vanishes.

We are interested in what becomes of this last property upon turning
on a weak interaction. How rapidly does the largest absolute connected
correlation over all eigenstates decay, on average over the disorder,
as the length of an interval separating the two supports increases?
We seek an estimate uniform in the length of the chain.

To see why the spacings between energy levels might enter this question,
consider two configurations of the noninteracting spins which differ at
two distant sites. In either the normalized sum or the normalized
difference of the two product states, the $z$-components of the spins
at these sites take the values $\pm1$ with equal probability, whereas
their product is constant. Their absolute connected correlation is
therefore one. Replacing these two eigenvectors by their normalized sum and
difference, keeping the eigenvalues fixed, changes the Hamiltonian
in operator norm by at most the absolute difference of the two energies
(cf.~\cite[Section~V.C]{BFG}). Here the perturbation is chosen after
the fields are known. In the problem below, the matrices defining
the interaction are fixed in advance.

Small spacings are inevitable. Already for $n$ noninteracting spins
there are $2^n$ eigenvalues in $[-n,n]$, so that the minimum spacing
is at most $2n/(2^n-1)$. How likely is it that two levels
lie within $e^{-an}$ of one another for a fixed, sufficiently large $a$?

In his work on many-body localization for a random Ising chain,
Imbrie \cite[(1.3)]{I} introduced the assumption of \emph{limited level
attraction} (LLA) on the minimum spacing of the \emph{interacting}
Hamiltonian. More recently, De Roeck, Hannani, and Huveneers
\cite{DHH} used this hypothesis to prove a stretched exponential
bound on eigenstate correlations for a class of spin chains with
weak, exponentially decaying interactions.

We recall the Hamiltonian in \cite[(1.2)]{DHH},
\begin{equation}\label{eq:H}
 H_n=\sum_{x=1}^n h_x Z_x+
 \sum_{I\subseteq[1,n]}\gamma^{|I|}\xi_I W_I,
\end{equation}
on $\cH_n\defeq(\C^2)^{\otimes n}$, describing a chain of $n$ spins with free
boundary conditions. The second sum is over nonempty intervals of
$[1,n]\defeq\{1,\ldots,n\}$.
$Z_x$ denotes the Pauli matrix $Z=\diag(1,-1)$ acting on the $x$-th
factor, and $W_I$ is a deterministic self-adjoint operator supported
in $I$, with $\|W_I\|\le1$. The $h_x$ and $\xi_I$, including the $\xi_{\{x\}}$,
are mutually independent and uniformly distributed on $[0,1]$. The parameter
$\gamma>0$ is small.

Denote by $g_n\defeq\gap(H_n)$ the minimum distance between any two
eigenvalues, counted with multiplicity. The assumption of limited level
attraction is that there exist $C_0<\infty$ and $\nu>0$, independent of
$n$, such that
\begin{equation}\label{eq:LLA}
 \PP(g_n<\e)\le C_0^n\e^\nu
 \qquad(n\ge 1,\ \e>0)
\end{equation}
and similarly for the restriction of \eqref{eq:H} to any subinterval.
For translation-covariant interactions, as will be the case throughout
this note, the law of the spectrum of the restriction depends only on
the length of the subinterval.

Under \eqref{eq:LLA}, for $\gamma$ sufficiently small depending on
$C_0,\nu$, De Roeck, Hannani, and Huveneers \cite[Theorem~1]{DHH}
construct a quasi-local unitary diagonalizing \eqref{eq:H}. In measuring
how far a local observable spreads under conjugation, they count only
sites outside a random collection of exceptional intervals. In
particular, the absolute connected correlation of two observables of
norm one, maximized over \emph{all} eigenstates and then averaged over
the disorder, decays stretched exponentially in the length of an
interval separating their supports \cite[Corollary~2]{DHH}.

To see why one might expect \eqref{eq:LLA}, suppose first that the
$W_I$ are diagonal in the joint eigenbasis of the $Z_x$, hereafter
called the spin basis. Given two distinct spin configurations, fix a
site $x$ at which they differ. Conditionally on all the disorder
except $h_x$, the difference of their energies is an affine function
of $h_x$ of slope $\pm2$. The probability that its absolute value
is less than $\e$ is therefore at most $\e$. Summing over pairs gives
\eqref{eq:LLA} with $C_0=4$ and $\nu=1$. For general $W_I$, even
though the spectrum is almost surely simple (see Section~\ref{ssec:one}),
one loses this elementary transversality property.

The minimum spacing over the entire spectrum in \eqref{eq:LLA} should
be distinguished from local spectral statistics. For the Quantum Sun
model with sufficiently rapidly decaying couplings and a suitable bath
Hamiltonian, De Roeck and Hannani \cite[Theorem~2 and p.~13]{DH} prove
convergence to Poisson statistics near zero. As they point out, their
argument gives no bound on the minimum spacing. For such a bound in a
block Anderson model with the tensor product of spin spaces replaced
by a direct sum, see Imbrie and Mavi \cite[Theorem~1.3]{IM}.

Does \eqref{eq:LLA} follow from the assumptions on the disorder and
the interaction? We show that it can fail even for a single interaction
fixed independently of $n$ and $\gamma$.

If \eqref{eq:LLA} fails, what becomes of the correlations? We give
an example for which the correlations decay exponentially and the
quasi-local diagonalization of \cite[Theorem~1]{DHH} still holds.
Yet an arbitrarily small perturbation suffices to violate every
stretched exponential bound, even for translates of a fixed two-site
observable. In both cases, local spin memory persists for all time.

Both examples have interactions of unbounded range. In a companion
paper~\cite{Ros}, currently in preparation, we construct a translation-covariant
interaction of fixed finite range for which both \eqref{eq:LLA} and
the stretched exponential bound on eigenstate correlations fail.
We do not address \eqref{eq:LLA} for the original model of Imbrie
\cite{I}.

\subsection{Statement of the main results}\label{ssec:results}

Given a unit vector $\psi\in\cH_n$ and operators $A,B$ on $\cH_n$, we
write $\Cov_\psi(A,B)\defeq\ip{\psi}{AB\psi}
-\ip{\psi}{A\psi}\ip{\psi}{B\psi}$. We denote by $\mathcal E_n$
an orthonormal eigenbasis of $H_n$. The two observables in our lower bound
are translates of the same operator $J$ on $\C^2\otimes\C^2$ given by
\begin{equation}\label{eq:J}
 J\ket{+,-}=\ii\ket{-,+},\quad J\ket{-,+}=-\ii\ket{+,-},\quad
 J\ket{+,+}=J\ket{-,-}=0.
\end{equation}
Here $\ket{+},\ket{-}$ denote the eigenvectors of $Z$ with eigenvalues
$1,-1$, respectively. We denote by $J_x$ the translate of $J$ to
$[x,x+1]$. Note that $J$ is self-adjoint, has norm one, and preserves
the sum of the two spins. For $n$ even, we call the kernel of $\sum_{x=1}^n
Z_x$ the neutral sector. Throughout, $\log$ is the natural logarithm.

\begin{theorem}\label{th:main}
There exists a family of interactions $(W_I(\lambda))_I$, affine in
$\lambda\in[0,1]$ and independent of $n$ and $\gamma$, with the
following properties. The $W_I(\lambda)$ are translates of real
symmetric contractions preserving the total magnetization
$\sum_{x=1}^n Z_x$. For intervals of length one and two they are
given by $Z$ and $Z\otimes Z$, respectively. For $0<\gamma\le1/8$,
the following assertions hold.
\begin{enumerate}
\item For each fixed $\lambda\in[0,1]$, the spectrum of $H_n$ is
almost surely simple. For every $a>0$ and $n\ge129$,
\begin{equation}\label{eq:exp}
 \PP(g_n<e^{-an})\ge \exp\big[-C(1+a+|\log\gamma|)(\log n)^2\big].
\end{equation}
\item For $\lambda=0$, all three conclusions of \cite[Theorem~1]{DHH} hold with
$c=1/6$, any $\alpha\in(0,1)$ and a numerical $C$, uniformly in $n\ge1$ and
$0<\gamma\le1/8$. Moreover, if $A$ and $B$ are contractions supported on
opposite sides of an interval of $d\ge1$ sites, then
\begin{equation}\label{eq:upper}
 \EE\max_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|\le C\gamma^{cd}.
\end{equation}
\item Let $r\ge256$ be an integer, $2^{14-3r}\le\lambda\le1$ and
$k=4\lfloor\log_2 r\rfloor+10$. Whenever $[x-9,x+r+k-10]\subseteq[1,n]$,
\begin{equation}\label{eq:corr}
 \EE\frac{1}{|\mathcal E_n|}\sum_{\psi\in\mathcal E_n}
 |\Cov_\psi(J_x,J_{x+r})|
 \ge \exp\big[-C(1+|\log\gamma|)(\log r)^2\big].
\end{equation}
\end{enumerate}
One may take $C=15$ in \eqref{eq:exp}, $C=1$ and $c=1/6$ in
\eqref{eq:upper}, and $C=27$ in \eqref{eq:corr}. For $n$ even,
the same estimates on the spacings and correlations hold upon
restriction to the subspace of zero magnetization.
\end{theorem}

We point out a few consequences of Theorem~\ref{th:main}. If \eqref{eq:LLA}
were true, then taking $\e=e^{-an}$ with $a\nu>\log C_0$ would give
an upper bound exponentially small in $n$, contradicting
\eqref{eq:exp}. It is worth emphasizing that the failure occurs
already at the exponential scales relevant to the localization
argument (cf.~\cite[(5.1)]{I} and \cite[(11.6)--(11.7)]{DHH}). Moreover, the two levels
responsible for the small spacing can be taken in the same
magnetization sector.

For $\lambda=0$, the exponential decay in \eqref{eq:upper} relies on
the hypothesis that an interval separates the supports, as we explain
in Section~\ref{rmk:interleaved}.

For \emph{every} fixed $\lambda>0$,
\eqref{eq:corr} holds at all distances
$r\ge\max\{256,(\log_2(1/\lambda)+14)/3\}$, provided
$[x-9,x+r+k-10]\subseteq[1,n]$. Since
$\exp(-C(\log r)^2)$ decays more slowly than
$\exp(-c r^\alpha)$ for any $c,\alpha>0$, the bound of
\cite[Corollary~2, (1.12)]{DHH} fails even with the maximum over
eigenstates replaced by the average. The perturbation is small
in an exponentially weighted norm. Indeed, setting
$\Delta\Phi_I\defeq\gamma^{|I|}\xi_I(W_I(\lambda)-W_I(0))$, we have,
for $0<b<|\log\gamma|$,
\begin{equation}\label{eq:small}
 \sup_x\sum_{I\ni x}e^{b|I|}\|\Delta\Phi_I\|
 \le \lambda\sum_{\ell\ge298}\ell(e^b\gamma)^\ell.
\end{equation}
The contribution we exhibit in \eqref{eq:corr} comes from a rare
event and, on this event, from a fraction of order $r^{-8}$ of the
eigenstates. The lower bound is compatible with decay faster than
any inverse power of $r$ and gives no information on a typical
eigenstate for a typical realization of the disorder.

\medskip
In their numerical study of resonances extending across a chain,
Morningstar et al.\ \cite[Fig.~14 and (35)]{MCKLH} examined the
distribution of the minimum gap in a Floquet circuit in connection with
limited level attraction. In numerical work on the random-field
XXZ chain, Colbois, Alet, and Laflorencie
\cite{CAL} observed a marked difference between typical and averaged
longitudinal correlations at intermediate disorder. In subsequent
work on the random-field Heisenberg chain, Laflorencie, Colbois, and
Alet \cite{LCA} identified nearly degenerate pairs of eigenstates with
correlations of order one across the system.

\medskip
Abanin et al.\ \cite[Section~II.B of the preprint]{ABD} have suggested
on physical grounds that a failure of limited level attraction would
require additional symmetries. In our examples, the projections recording
the occurrences of certain
spin configurations commute with the Hamiltonian
(Section~\ref{ssec:words}). Even within the sector of zero
magnetization, their joint eigenspaces give a decomposition into
invariant subspaces.
For examples of such Hilbert space fragmentation in constrained
systems, see \cite{Sala,KHN}, and for an algebraic formulation, see
\cite{MM}. We show in Section~\ref{sec:memory} that in both of our
examples local spin memory persists for all time.

\medskip
Borgnia et al.\ \cite[Example~I.1]{BFG} give an example of a localized
chain of free fermions for which the minimum spacing is identically
zero. They subtract the sample mean from the random potential so that
the vacuum and the filled chain have the same energy. On each subspace
of fixed particle number, this amounts to adding a scalar to the
Hamiltonian and hence leaves all the spacings unchanged. In our
examples, the spectrum is almost surely simple and \eqref{eq:exp}
holds in the sector of zero magnetization whenever $n$ is even.

For a chain with localized integrals of motion, Borgnia et al.\
\cite[Theorem~I.20]{BFG} characterize the stability of this property
under arbitrary Hermitian perturbations of operator norm at most
$e^{-an}$, for $a>0$ fixed. The upper bound in \cite[(I.44)]{BFG} on
the probability of a small spacing at a single exponential scale
decays like an inverse power of $n$ and is compatible with
\eqref{eq:exp}. Here the change in the matrices $W_I$ leading to
\eqref{eq:corr} is fixed independently of the disorder, $n$, and
$\gamma$. The perturbation can be made arbitrarily small in the
weighted norm of \eqref{eq:small}.

\begin{samepage}
\subsection{An obstruction to quasi-local diagonalization}\label{ssec:obstruction}

In measuring how far an observable spreads under conjugation, De Roeck,
Hannani, and Huveneers \cite[Theorem~1]{DHH} count only sites outside a
random set $\mathcal R_n$. Thus, a large correlation
between distant spins could be consistent with the locality estimate if
$\mathcal R_n$ covered the intervening sites. What matters here is the
locality of the events defining $\mathcal R_n$.
\par
\end{samepage}

More precisely, given $c>0$ and $0<\alpha<1$, suppose that
\begin{equation}\label{eq:cover}
 \mathcal R_n=\bigcup_{I:\,B_I\ {\rm occurs}} I,\qquad
 \PP(B_I)\le\gamma^{c|I|^\alpha},
\end{equation}
where $B_I$ is measurable with respect to the $h_x$ for $x\in I$
and the $\xi_J$ for $J\subseteq I$. For $S\subseteq[1,n]$, set
$\ell_n(S)\defeq|S\setminus\mathcal R_n|$. We use only one of the two
conjugations in \cite[(1.6)--(1.7)]{DHH} and
test it only on translates of \eqref{eq:J}.
\begin{samepage}
\begin{proposition}\label{prop:obstruction}
Fix $0<\lambda\le1$ and $0<\gamma\le1/8$. For $n\ge2$, suppose $\mathcal R_n$
satisfies \eqref{eq:cover} and $U$ is a measurable unitary with $U^\dagger
H_nU$ diagonal in the spin basis. For $S_x=[x,x+1]$, suppose almost surely for
every $1\le x<n$ that
\begin{equation}\label{eq:local}
 U^\dagger J_x U=\sum_{I\supseteq S_x} A_{x,I},\qquad
 \sum_{I\supseteq S_x}\gamma^{-c\ell_n(I\setminus S_x)}\|A_{x,I}\|\le C_n,
\end{equation}
where $A_{x,I}$ is supported in $I$ and $C_n$ may be random. Then for every
fixed $0<p\le\infty$, as $n\to\infty$,
\begin{equation}\label{eq:cost}
 \log\|C_n\|_{L^p}\ge
 \frac{c|\log\gamma|}{2}\,\EE\,\ell_n([1,n])-O\big((\log n)^{2/\alpha}\big).
\end{equation}
The implicit constant depends only on $c,\alpha,\gamma,\lambda,p$.
\end{proposition}
\end{samepage}
\pagebreak[3]

For each $j\ge1$, at most $j$ intervals of length $j$ contain a given site.
Consequently, \eqref{eq:cover} implies
\begin{equation}\label{eq:rho}
 \sup_x\PP(x\in\mathcal R_n)\le
 \rho\defeq\sum_{j\ge1}j\gamma^{cj^\alpha}.
\end{equation}
For fixed $c,\alpha$, the right-hand side tends to zero as
$\gamma\downarrow0$. As soon as $\rho<1$, we have
$\EE\ell_n([1,n])\ge(1-\rho)n$. Thus, every fixed positive moment
of $C_n$ grows at least exponentially in $n$. In particular, for
any fixed $\lambda>0$, there are no $c,\alpha,C,\gamma_0$ for which
conclusions (i) and (ii) of \cite[Theorem~1]{DHH} hold for all $n$
and $0<\gamma<\gamma_0$. Indeed, these conclusions would give
\eqref{eq:local} with $C_n=C$.

The uniformity in $\gamma$ is essential here. At fixed $\gamma$ and
sufficiently small $c$, one can have $\mathcal R_n=[1,n]$ surely. For example,
for $n\ge2$ and $u=\gamma^c\ge 2^{-1/2}$, take
\begin{equation}
 B_{\{x\}}=\{h_x<u\},\qquad
 B_{[x,x+1]}=\{\max(h_x,h_{x+1})\ge u\},
\end{equation}
with all other events empty. Since $1-u^2\le u^2\le u^{2^\alpha}$,
\eqref{eq:cover} holds. Using only the full interval in \eqref{eq:local} then
gives $C_n=1$ for every diagonalization. The same choice works for both
conjugations of arbitrary observables, and the full diagonal Hamiltonian has
norm at most $n/(1-\gamma)$.

\subsection{Idea of the proof}\label{ssec:idea}

The point of the construction is the disparity between the length of
an interval and the dimension of its spin space. On an interval of
length $4m+10$, we arrange for two levels to have a spacing of at most
$2Tq^{2^{m-1}}$ on an event of probability at least
$\frac12(qT/(4m))^m$. Here $T=\gamma^{4m+10}$ is the prefactor of the random
amplitude $\xi_I$ in \eqref{eq:H}, and we may choose $q\in(0,1/4)$. For
fixed $\gamma,q$, the negative logarithm of the probability is thus
at most of order $m^2$, while that of the spacing is at least of
order $2^m$. In particular, by taking $q$ sufficiently small, we can
make the spacing smaller than the strength of the interaction
between two such intervals at a distance of order $2^m$.

The elementary observation in Section~\ref{sec:doublet} is that such a
splitting can be realized as twice the least singular value of a
bidiagonal matrix of size $2^{m-1}$. The entries on the diagonal are
linear forms in $m$ differences of fields shifted by the neighboring Ising
couplings. The product of these entries governs the splitting. To realize
this matrix in the spin
chain, we encode each of the $2^m$ sign configurations by a word of
length $4m+10$. The words have the property that two occurrences,
even of words of different lengths, are either identical or disjoint.
This allows us to prescribe the interaction on every translate of
every such interval simultaneously.

Taking $m=\lceil\log_2 n\rceil$, we see in Section~\ref{ssec:one} that a
single such interval suffices to violate \eqref{eq:LLA}, irrespective
of the value of $\lambda$. For $\lambda=0$, we can diagonalize the
Hamiltonian on each word separately. The corresponding changes of
basis commute, and we show in Section~\ref{sec:positive} that their
product gives the desired quasi-local diagonalization.

For $\lambda>0$, we couple two words by a rank-one operator on their
tensor product. Its strength can be much smaller than the distance
from either pair of levels to the rest of the spectrum of its word,
yet much larger than either splitting. One of the four eigenvectors
arising from the two pairs is then close to a prescribed entangled
state. In Section~\ref{sec:proof}, we use this eigenvector to prove
\eqref{eq:corr} and Proposition~\ref{prop:obstruction}. The key point
for the latter is that the event producing this state is independent
of the disorder in the interval between the two words.

Finally, in Section~\ref{sec:further}, we prove the assertions about
spin memory and magnetization transfer and show that both
counterexamples persist for a single family of interactions decaying
faster than $\exp(-R^p)$ for every $p>0$, where $R$ denotes the length
of the interval. The number of spins on which an individual term acts
remains unbounded.

\subsection*{Statement on AI use}
The author used OpenAI's Astra-6.3 in ChatGPT and Codex to develop
and check mathematical arguments, to search the literature, and to
draft and revise this note. Opus~5.6 and Gemini~Carbon~4 were used
in two rounds of independent review of earlier drafts. Gemini~4~Neon
was used for an independent literature search and citation audit.

\pagebreak[3]
\section{Construction of the interaction and failure of limited level attraction}\label{sec:implementation}

We construct the interactions of Theorem~\ref{th:main} and prove
assertion (1) of the theorem.

\subsection{A pair of nearly degenerate eigenvalues}\label{sec:doublet}

We begin with the finite-dimensional observation underlying both
examples. The form of the diagonal part of the matrix below is
dictated by the random field in \eqref{eq:H}. Our freedom is in
the choice of the perturbation $V$, which must be independent of
the field.

Fix $m\ge 3$ and put $D=2^{m-1}$. Enumerate the sign vectors $s\in\{-1,1\}^m$
with first coordinate $+1$ as $s^1,\ldots,s^D$, where
\begin{equation}\label{eq:signs}
 s^1=(1,1,\ldots,1),\qquad s^D=(1,-1,1,\ldots,1).
\end{equation}
We order the remaining vectors lexicographically. Identifying
$\C^{2^m}$ with the space spanned by the orthonormal basis
$(\ket{s})_{s\in\{-1,1\}^m}$, we set
\begin{equation}\label{eq:pq}
 p_j=2^{-1/2}(\ket{s^j}+\ket{-s^j}),\qquad
 q_j=2^{-1/2}(\ket{s^j}-\ket{-s^j}).
\end{equation}
Define a real symmetric contraction $V$ by
\begin{equation}\label{eq:V}
 V=\sum_{j=1}^{D-1}\big(\ket{p_{j+1}}\bra{q_j}
                 +\ket{q_j}\bra{p_{j+1}}\big).
\end{equation}
Observe that $V$ interchanges $q_j$ and $p_{j+1}$ for $1\le j<D$
and vanishes on the span of $p_1,q_D$. For $v\in\R^m$ and $t>0$,
consider
\begin{equation}\label{eq:K}
 K(v,t)=\diag_{s}(s\cdot v)+t V.
\end{equation}
Since the diagonal operator in \eqref{eq:K} interchanges $p_j$ and
$q_j$ up to the factor $s^j\cdot v$, we have, in the ordered basis
$p_1,\ldots,p_D,q_1,\ldots,q_D$,
\begin{equation}\label{eq:block}
 K(v,t)=
 \begin{pmatrix}0&M\\ M^*&0\end{pmatrix},\qquad
 M=\diag(d_1,\ldots,d_D)+t S,\quad
 d_j=s^j\cdot v,\quad S_{i j}=\Id_{i=j+1}.
\end{equation}
We denote by $P_0$ the orthogonal projection onto $\operatorname{span}\{p_1,q_D\}$.

In the basis $p_1,q_1,\ldots,p_D,q_D$, the matrix in
\eqref{eq:block} is the one-particle Hamiltonian of an open
Su--Schrieffer--Heeger chain with successive hopping amplitudes
$d_1,t,d_2,t,\ldots,t,d_D$. The recursion in the proof below is
the usual one for an approximate zero-energy edge state
(cf.~\cite[(1.44)--(1.45) of the preprint]{AOP}).

\begin{lemma}\label{lem:split}
If $\max_j|d_j|\le qt$ with $0<q<1/4$, the two central eigenvalues of $K$ are
$\pm\sigma$, where
\begin{equation}\label{eq:sg}
 \sigma=s_{\min}(M)\le t q^D.
\end{equation}
All other eigenvalues lie within $qt$ of $t$ or $-t$. The spectral projection
$P$ of the central pair satisfies $\|P-P_0\|\le 2q$.
\end{lemma}

\begin{proof}
By \eqref{eq:block}, the eigenvalues of $K$ are the singular values
of $M$ and their negatives. As $tS$ has $D-1$ singular values equal
to $t$ and one equal to zero, the assertion about the noncentral
eigenvalues follows immediately from $\|\diag(d_1,\ldots,d_D)\|\le qt$.

To estimate the remaining singular value, we solve all but the last
equation in $M^*u=0$. More precisely, we set
\begin{equation}
 u_1=1,\qquad u_{j+1}=-\frac{d_j}{t}u_j
 =(-1)^j\prod_{i=1}^j\frac{d_i}{t},\qquad 1\le j<D.
\end{equation}
Since $M^*u=d_Du_De_D$ and $\|u\|\ge1$, we obtain
\begin{equation}
 s_{\min}(M)=s_{\min}(M^*)\le\frac{\|M^*u\|}{\|u\|}
 \le |d_Du_D|=t\prod_{j=1}^D\frac{|d_j|}{t}\le tq^D.
\end{equation}
Finally, $V^2=\Id-P_0$ and $\|KP\|\le tq^D$. Since the projections
$P,P_0$ have the same rank, we conclude that
\begin{equation}
 \|P-P_0\|=\|(\Id-P_0)P\|=\|VP\|
 \le t^{-1}\big(\|KP\|+\|\diag_s(s\cdot v)P\|\big)
 \le q^D+q\le2q. \qedhere
\end{equation}
\end{proof}

\subsection{Spin configurations and invariant subspaces}\label{ssec:words}
We now explain how to realize the matrix \eqref{eq:K} in the spin
chain. There are two issues. The field variables in \eqref{eq:H}
are nonnegative, and we want all the configurations in
\eqref{eq:pq} to have the same magnetization. We therefore represent
each $s_j$ by the pair $(s_j,-s_j)$, so that the corresponding
coefficient is a difference of fields. We also have to ensure that
translates of the interaction, including those acting on intervals
of different lengths, do not destroy the subspace on which we realize
\eqref{eq:K}. This is the reason for the additional fixed spins in
the definition below.

In the $Z$ basis, write $+$ and $-$ for the two spin values. For each $m\ge 8$, set
\begin{equation}\label{eq:lengths}
 k_m=4m+10,\qquad \mathcal D_m=\{2^m,\ldots,2^{m+1}-1\}.
\end{equation}
For a sign vector $s$ of length $m$, form the word of length $k_m$
\begin{equation}\label{eq:word}
 w_m(s)=(+,+,+,+,-)\,
 \prod_{j=1}^m (s_j,-s_j,+,-)\,
 (+,-,-,-,-),
\end{equation}
where the product denotes concatenation. Identifying $+$ with $1$
and $-$ with $0$, we see that these words form a subfamily of the
variable-length non-overlapping code of Bilotta
\cite[Definition~2.2, Proposition~2.2 and Corollary~2.1 of the preprint]{Bil}
with parameter $4$. Our choice of the interior ensures that each
word is neutral and that the variable spins occur in adjacent opposite
pairs.

For completeness, let us verify the nonoverlap property. The only run of
four pluses is the initial one, and the only run of
four minuses is the terminal one. Consequently, if two occurrences
intersect, they coincide as intervals. Indeed, an overlap of length
at most three between a suffix and a prefix is impossible. In a longer
overlap, the four pluses force the starting positions to coincide, and
the four minuses then force the endpoints to coincide. The same
argument rules out strict containment.

We denote by $\cK_m\subset\cH_{k_m}$ the $2^m$-dimensional subspace
spanned by the $\ket{w_m(s)}$. Hereafter, the identification of
$\ket{s}$ with $\ket{w_m(s)}$ allows us to regard $V$ as an operator
on $\cK_m$ and $p_j,q_j$ as elements of $\cK_m$.

For an interval $I$ of length $k_m$, let $P_I$ be the projection onto $\cK_m$ on
$I$, tensored with the identity elsewhere. We call such intervals word
intervals. Let $V_I$ be \eqref{eq:V} on $\cK_m$, extended by zero on its
orthogonal complement in $\cH_{k_m}$. Take $W_1=Z$ and $W_2=Z\otimes Z$. For
$|F|>2$, $W_F(\lambda)$ is the sum of the following two terms, each understood
to be zero if the corresponding condition on $|F|$ is not satisfied.
\begin{enumerate}
\item If $|F|=k_m$, the first term is $V_F$.
\item If $|F|=k_m+r$ for $r\in\mathcal D_m$, the second term is
\begin{equation}\label{eq:bridge}
 \lambda\pr{\Omega_m}_{\mathrm{ends}}\otimes\Id_{\mathrm{middle}},
 \qquad \Omega_m=\frac{p_1\otimes p_1+q_D\otimes q_D}{\sqrt2}.
\end{equation}
The two ends are the first and last $k_m$ sites of $F$, whose starting
positions differ by $r$.
\end{enumerate}
There is at most one choice in each rule, since the sets
$k_m+\mathcal D_m$ are disjoint. Suppose both rules apply. A word
on $F$ cannot contain a word on either of its ends. Thus the two
operators act on orthogonal subspaces, and their sum is a contraction.
We emphasize that both terms are multiplied by the \emph{same} random
variable $\xi_F$ in \eqref{eq:H}.

\pagebreak[3]
The matrices $W_F(\lambda)$ are real symmetric. Since every word has
magnetization zero, the interaction preserves magnetization. Only the
second term depends on $\lambda$. Since $k_m+r\ge k_8+2^8=298$, we find, for
every site $x$,
\begin{equation}
 \begin{aligned}
 \sum_{F\ni x}e^{b|F|}\|\Delta\Phi_F\|
 &\le \lambda\sum_{\ell\ge298}(e^b\gamma)^\ell
       \sum_{\substack{F\ni x\\|F|=\ell}}1
 \le \lambda\sum_{\ell\ge298}\ell(e^b\gamma)^\ell,
 \end{aligned}
\end{equation}
which gives \eqref{eq:small}.

We claim that each $P_I$ commutes with $H_n$. Indeed, by nonoverlap,
for two distinct word intervals $I,I'$ with nonempty intersection,
\begin{equation}\label{eq:nonoverlap}
 P_IP_{I'}=0,\qquad P_IV_{I'}=V_{I'}P_I=0,
\end{equation}
where the second identity follows from $V_{I'}=P_{I'}V_{I'}P_{I'}$.
For \eqref{eq:bridge} we apply the same argument to each end separately.
If an end coincides with $I$, the operator preserves the word subspace
there. If both ends miss $I$, it acts as the identity on $I$, even if
its middle crosses $I$. Finally, all the diagonal terms commute with
$P_I$, as desired.

\subsection{The effective fields}\label{ssec:fields}
The first and last letters of each word are fixed. The two Ising bonds crossing
its boundary therefore act as fields on the neighboring exterior sites,
whenever these sites are present. Inside $I$, the field and Ising terms,
together with $\gamma^{k_m}\xi_I V_I$, restrict to $K(v,t)+c_I\Id$ on $\cK_m$.
The scalar $c_I$ collects the contributions from the fixed letters, the bonds
between fixed letters, and the bonds within the variable pairs. In
Sections~\ref{ssec:one} and~\ref{ssec:two}, we include the scalar
terms $c_I\Id$ and the boundary fields of all the designated words
in the Hamiltonian $H_{\rm rest}$ on the remaining spins.

Put $f_x=h_x+\gamma\xi_{\{x\}}$ and $b_x=\gamma^2\xi_{[x,x+1]}$.
In a designated interval $I$, let $a_j$ denote the position of $s_j$ in
\eqref{eq:word}. The four consecutive spins starting at $a_j-1$ are
$(-,s_j,-s_j,+)$. Thus the fields on the middle two sites and the
three bonds incident to these sites contribute
\begin{equation}
 \begin{aligned}
 &f_{a_j}s_j-f_{a_j+1}s_j-b_{a_j-1}s_j-b_{a_j}s_j^2-b_{a_j+1}s_j\\
 &\qquad=(f_{a_j}-f_{a_j+1}-b_{a_j-1}-b_{a_j+1})s_j-b_{a_j}.
 \end{aligned}
\end{equation}
Absorbing the last term into $c_I$, we obtain
\begin{equation}\label{eq:params}
 t=\gamma^{k_m}\xi_I,\qquad
 v_j=f_{a_j}-f_{a_j+1}-b_{a_j-1}-b_{a_j+1}.
\end{equation}

Condition on the $\xi$'s. The variables $v_j$ are independent, since the
pairs of fields are disjoint. Each $v_j$ is the difference of two
independent uniform random
variables on $[0,1]$, shifted by at most $\gamma+2\gamma^2<1/4$ in
absolute value. The unshifted difference has density $(1-|u|)_+$.
Consequently, the conditional densities are at most one everywhere
and at least $1/2$ on $[-1/4,1/4]$. With $T=\gamma^{k_m}$ and $0<q<1/4$,
we obtain
\begin{equation}\label{eq:event}
 \begin{aligned}
 \PP\left(\left.\max_j|v_j|\le\frac{qT}{4m}\ \right|\ (\xi_J)_J\right)
 &=\prod_{j=1}^m\PP\left(\left.|v_j|\le\frac{qT}{4m}\ \right|\ (\xi_J)_J\right)
 \ge \left(\frac{qT}{4m}\right)^m.
 \end{aligned}
\end{equation}
For disjoint intervals, the field restrictions are conditionally
independent, so the lower bounds multiply. On the event in
\eqref{eq:event}, provided $t\ge T/4$, we have
\begin{equation}
 \max_{1\le j\le D}|s^j\cdot v|\le\sum_{i=1}^m|v_i|
 \le \frac{qT}{4}\le qt,
\end{equation}
which is precisely the hypothesis of Lemma~\ref{lem:split}.

\pagebreak[3]
\subsection{Simplicity of the spectrum and failure of limited level attraction}\label{ssec:one}
Fix $n,\gamma,\lambda$ and condition on the interaction amplitudes. The
discriminant of the characteristic polynomial of $H_n$ is a polynomial
in the $h_x$. To see that it does not vanish identically, take
$h_x=M2^x$. The signed sums of powers of two are distinct. Indeed,
if $j$ is the last site at which two configurations $\sigma,\sigma'$
differ, then
\begin{equation}
 \left|\sum_{x=1}^n 2^x(\sigma_x-\sigma'_x)\right|
 \ge 2\left(2^j-\sum_{x=1}^{j-1}2^x\right)=4.
\end{equation}
The interaction has norm independent of $M$, so the spectrum is
simple for $M$ sufficiently large. The zero set of the discriminant
therefore has Lebesgue measure zero, in particular in $[0,1]^n$.

We turn to the proof of \eqref{eq:exp}. Once a word occurs
on $I$, the only terms in $H_n$ that can couple its variable spins
to the rest of the chain are those of the form \eqref{eq:bridge}
having $I$ as one of their two ends.
For $n\ge129$, set $m=\lceil\log_2 n\rceil\ge8$ and take $I$ to be the first
$k_m$ sites. Since $2^m\ge n$, an interval of length $k_m+r$ with
$r\in\mathcal D_m$ cannot be contained in $[1,n]$. Consequently, the
restriction of $H_n$ to $\cK_m\otimes\cH_{n-k_m}$ is of the form
\begin{equation}\label{eq:one}
 H_n= K(v,t)\otimes\Id+\Id\otimes H_{\rm rest}.
\end{equation}
On the event that $\xi_I\ge1/2$ and the field restriction in
\eqref{eq:event} holds with $q=e^{-2a-4}$, we apply Lemma~\ref{lem:split}.
Adding the same eigenvalue of $H_{\rm rest}$ to each of the two
central eigenvalues of $K(v,t)$, we obtain, since $D\ge n/2$,
\begin{equation}
 g_n\le 2tq^D\le 2e^{-(a+2)n}<e^{-an}.
\end{equation}
We first condition on the $\xi$'s and then integrate over
$\{\xi_I\ge1/2\}$. By \eqref{eq:event},
\begin{equation}
 \PP(g_n<e^{-an})\ge \frac12\left(\frac{q\gamma^{k_m}}{4m}\right)^m.
\end{equation}
Since $k_m\le21m/4$, $\log(4m)\le m/2$ and $m\le(8/7)\log_2 n$,
\begin{equation}
 \begin{aligned}
 -\log\PP(g_n<e^{-an})
 &\le\log 2+m\big(2a+4+\log(4m)+k_m|\log\gamma|\big)\\
 &\le\tfrac{21}{4}(1+a+|\log\gamma|)m^2\\
 &\le15(1+a+|\log\gamma|)(\log n)^2.
 \end{aligned}
\end{equation}
This proves \eqref{eq:exp}.

For $n$ even, $H_{\rm rest}$ preserves the nontrivial subspace
of zero magnetization of the remaining $n-k_m$ spins. Choosing the common
eigenvalue in this subspace gives the assertion in the neutral sector, since
each word has magnetization zero.

The same argument gives information at still smaller scales. Indeed, for any
real $s\ge n\ge129$ with $4\lceil\log_2 s\rceil+10\le n$, choose
$m=\lceil\log_2 s\rceil$ and $q=e^{-4}$. Again $2^m\ge n$, and now $D\ge s/2$.
Thus, both for the full spectrum and, when $n$ is even, for the spectrum in the
sector of zero magnetization,
\begin{equation}\label{eq:finer-spacing}
 \PP(g_n<e^{-s})\ge\exp\big[-15(1+|\log\gamma|)(\log s)^2\big].
\end{equation}
In particular, $s=n^p$ is admissible for every fixed $p\ge1$ once $n$ is large
enough.

Imbrie \cite[(5.8)]{I} also discusses a weakening of his
Assumption~A2. As in \cite[(I.42)]{BFG}, we understand the proposed
estimate to hold with the same constants for all $n$ and all
sufficiently small $\widetilde\e>0$. Even this weaker estimate fails
for our examples.
Indeed, taking $s=n^2$ in \eqref{eq:finer-spacing} and
$\widetilde\e=e^{-n}$ in the proposed upper bound, we would have,
for some fixed $\nu,c_4>0$ and all sufficiently large $n$,
\begin{equation}
 e^{-60(1+|\log\gamma|)(\log n)^2}
 \le\PP(g_n<e^{-n^2})
 \le e^{-\nu n(1+c_4(\log n)^2)},
\end{equation}
which is impossible for fixed $\gamma$.

If we prescribe a single sufficiently small value of $\widetilde\e$
and allow $\nu,c_4$ to depend on it, then \eqref{eq:exp} does not
rule out such an estimate.

\pagebreak[3]
\subsection{The small-spacing exponent for the finite-dimensional model}\label{ssec:exponent}
In the proof of \eqref{eq:exp}, we let $m$ grow with $n$. Returning to
the matrix $K$ of Section~\ref{sec:doublet}, one might ask whether, for
fixed $m\ge3$, the power $D$ in \eqref{eq:sg} gives the correct order
of the probability of a small spacing. We answer this question for
completeness. The following proposition is not needed for the proof
of Theorem~\ref{th:main}.

\begin{proposition}\label{prop:exact}
Suppose the law of $v$ has bounded support and a bounded density which is
bounded from below by a positive constant in a neighborhood of the origin. Let
$t$ be independent of $v$, positive and bounded above. Then, for fixed $m$ and
sufficiently small $\e$,
\begin{equation}\label{eq:exponent}
 c_m \e^{m/D}\le \PP(2s_{\min}(M)<\e)\le C_m\e^{m/D}.
\end{equation}
The constants may depend on the two laws. If $t$ is bounded away from zero, the
same two-sided estimate holds for $\gap(K)$.
\end{proposition}

\begin{proof}
Choose $t_0>0$ such that $\PP(t\ge t_0)>0$. On the event
$\{t\ge t_0,\ \|v\|_\infty<c\e^{1/D}\}$, we may apply
Lemma~\ref{lem:split} with $q=mc\e^{1/D}/t$ for $\e$ sufficiently
small. Thus,
\begin{equation}
 \gap(K)\le 2s_{\min}(M)\le 2t\left(\frac{mc\e^{1/D}}{t}\right)^D
 \le 2(mc)^D t_0^{1-D}\e<\e,
\end{equation}
where we have chosen $c$ sufficiently small. By independence and the
lower bound on the density of $v$ near the origin,
\begin{equation}
 \PP(2s_{\min}(M)<\e)\ge
 \PP(t\ge t_0)\PP(\|v\|_\infty<c\e^{1/D})\ge c_m\e^{m/D}.
\end{equation}

For the reverse inequality, observe that
\begin{equation}\label{eq:det}
 F(v)\defeq \prod_{j=1}^D |s^j\cdot v|=|\det M|
 \le \|M\|^{D-1}s_{\min}(M).
\end{equation}
For the upper bound on $\PP(\gap(K)<\e)$ when $t\ge t_0$ almost surely,
we order the basis as $p_1,q_1,\ldots,p_D,q_D$. In this basis, $K$ is
tridiagonal with successive off-diagonal entries $d_1,t,d_2,\ldots,t,d_D$.
Deleting the last row and the first column of $z-K$ gives a triangular
matrix. Hence, for every $z\in\C$,
\begin{equation}
 |\adj(z-K)_{1,2D}|=t^{D-1}\prod_{j=1}^D|d_j|=t^{D-1}F(v).
\end{equation}
At a simple eigenvalue $\lambda$, the adjugate is the eigenprojection
multiplied by $\prod_{\mu\ne\lambda}(\lambda-\mu)$, counting
multiplicities. Taking $\lambda$ in a closest pair, we obtain
\begin{equation}
 t^{D-1}F(v)\le\|\adj(\lambda-K)\|
 =\prod_{\mu\ne\lambda}|\lambda-\mu|
 \le (2\|K\|)^{2D-2}\gap(K).
\end{equation}
If $K$ has a multiple eigenvalue, the adjugate vanishes there, so the
inequality between the first and last members still holds.

Since $\|K\|$ and the density of $v$ are bounded, it suffices in both
cases to prove
\begin{equation}
 \big|\{v\in\R^m:F(v)<b\}\big|\le C_m b^{m/D},\qquad b>0.
\end{equation}
This estimate is a special case of Thunder's criterion for the
finiteness of the volume of a sublevel set of a decomposable form
\cite[Proposition and proof of Lemma~5]{Thu}. We give a direct proof
for the present family of linear forms.

Order the forms $s^j\cdot v$ by increasing absolute value at $v$. Going through
the list in this order, retain a form if its coefficient vector is
linearly independent of those previously retained. Denote the absolute values
of the selected forms by $x_1\le\cdots\le x_m$. There are indeed $m$
such forms, since the sign vectors span $\R^m$.

\pagebreak[3]
An $i$-dimensional subspace of $\R^m$ contains at most $2^{i-1}$ of
our representatives. Indeed, projection onto some $i$ coordinates is
injective on the subspace, so it contains at most $2^i$ sign vectors,
which come in opposite pairs. Put $b_0=0$ and $b_i=2^{i-1}$ for
$1\le i\le m$. All the forms preceding the $i$-th retained form lie
in the span of the first $i-1$ retained forms. Thus, every form at a
position strictly after $b_{i-1}$ has absolute value at least $x_i$.
Since $b_m=D$, we conclude that
\begin{equation}\label{eq:ordered-product}
 F(v)\ge\prod_{i=1}^m x_i^{b_i-b_{i-1}}.
\end{equation}
Fix one of the finitely many choices of basis and signs. The coefficient
matrix is invertible with integer entries, so its absolute determinant
is at least one. It suffices, therefore, to bound the volume in the $x$
variables. Discarding a set of measure zero, we may
suppose that $0<x_1<\cdots<x_m$. Making the change of variables
\begin{equation}
 y=x_m,\qquad r_i=\frac{x_i}{x_{i+1}}\quad (1\le i<m),
\end{equation}
we have $0<r_i<1$ and $x_i=y\prod_{j=i}^{m-1}r_j$.
It follows from \eqref{eq:ordered-product} that
\begin{equation}
 F(v)\ge\prod_{i=1}^m x_i^{b_i-b_{i-1}}
     =y^{b_m}\prod_{j=1}^{m-1}r_j^{\sum_{i=1}^j(b_i-b_{i-1})}
       =y^D\prod_{j=1}^{m-1}r_j^{b_j}.
\end{equation}
Consequently, on $\{F<b\}$,
\begin{equation}
 0<y<b^{1/D}\prod_{j=1}^{m-1}r_j^{-b_j/D}.
\end{equation}

The derivative of the map $(r_1,\ldots,r_{m-1},y)\mapsto(x_1,\ldots,x_m)$
is upper triangular with diagonal entries $x_2,\ldots,x_m,1$. Its Jacobian is therefore
\begin{equation}
 \prod_{i=2}^m x_i=y^{m-1}\prod_{i=1}^{m-1}r_i^{i-1}.
\end{equation}
Integrating first in $y$, we see that the contribution of the piece under
consideration to the volume of $\{F<b\}$ is at most
\begin{equation}
 \begin{aligned}
 &\int_{(0,1)^{m-1}}\!
 \left(\int_0^{b^{1/D}\prod_{j=1}^{m-1}r_j^{-b_j/D}}y^{m-1}\dd y\right)
 \prod_{i=1}^{m-1} r_i^{i-1}\dd r_1\cdots\dd r_{m-1}\\
 &\qquad=\frac{b^{m/D}}{m}\prod_{i=1}^{m-1}
    \int_0^1r^{i-1-mb_i/D}\dd r
 =\frac{b^{m/D}}{m}\prod_{i=1}^{m-1}\int_0^1r^{i-1-m2^{i-m}}\dd r.
 \end{aligned}
\end{equation}
To see that all the integrals converge, observe that $i2^{-i}$ is
nonincreasing for $i\ge1$ and strictly decreasing for $i\ge2$.
Thus $m2^{i-m}<i$ for $1\le i<m$ and $m\ge3$.
Summing over the choices of basis and signs proves the desired bound.
For $m=2$, the corresponding integral is logarithmically divergent,
as is also seen from $F(v)=|v_1^2-v_2^2|$.
\end{proof}

By the density bounds in Section~\ref{ssec:fields} and the independence
of $\xi_I$ and $v$, Proposition~\ref{prop:exact} gives \eqref{eq:exponent}
for the spacing of the two central eigenvalues of $K$ with the
parameters \eqref{eq:params}.

\section{Quasi-local diagonalization and decay of correlations at \texorpdfstring{$\lambda=0$}{\unichar{955} = 0}}\label{sec:positive}

We now prove assertion (2) of Theorem~\ref{th:main}. The small spacings
produced in Section~\ref{ssec:one} occur also for
$\lambda=0$. They cause no difficulty here, since we can diagonalize
the Hamiltonian on each word separately. To control the change of basis
on a word, it suffices to estimate the spacings of its
\emph{unperturbed} diagonal part.

\subsection{Diagonalization by commuting rotations}\label{ssec:rotations}
For each word interval $I$ of length $k=k_m$, let $D_I^0=\diag_s(s\cdot v)$ on
$\cK_m$. Set
\begin{equation}\label{eq:bad}
 B_I=\{\gap(D_I^0)<\gamma^{k/2}\},\qquad
 \mathcal R=\bigcup_{I:\,B_I\ {\rm occurs}}I.
\end{equation}
For intervals of any other length, we set $B_I=\varnothing$. By
\eqref{eq:params}, $B_I$ is measurable with respect to the disorder
in $I$. Given $s\ne s'$, choose $j$ with $s_j\ne s'_j$. Conditionally
on all the disorder except $h_{a_j}$, the difference $(s-s')\cdot v$
is affine in $h_{a_j}$ with slope $\pm2$. Hence
\begin{equation}\label{eq:bad-prob}
 \PP(B_I)\le \sum_{s\ne s'}\PP\big(|(s-s')\cdot v|<\gamma^{k/2}\big)
 \le 4^m\gamma^{k/2}\le\gamma^{k/3},
\end{equation}
where we used $4^m\gamma^{k/6}\le 2^{2m-k/2}\le1$.
Thus \eqref{eq:cover} holds with $c=1/6$ and every $0<\alpha<1$.
In fact, summing only over word intervals, we find
\begin{equation}
 \sup_x\PP(x\in\mathcal R)\le\sum_{m\ge8}k_m\gamma^{k_m/3}
 \le \sum_{m\ge8}(4m+10)2^{-4m-10}<1.1\cdot10^{-11}.
\end{equation}

Let us order the diagonal entries of $D_I^0$ and the eigenvalues
of $K(v,t)$ increasingly, with multiplicities. Denote by $\mu_s$ the
eigenvalue of the same index as $s\cdot v$. We define a unitary $U_I$
on $\cK_m$ by requiring that
\begin{equation}
 K(v,t)U_I\ket{s}=\mu_sU_I\ket{s},\qquad
 \bra{s}U_I\ket{s}\ge0,
\end{equation}
and extend it by the identity on $\cK_m^\perp$.

These choices can be made measurably. For instance,
we break ties in the ordering of the diagonal entries lexicographically
and obtain an orthonormal basis of each eigenspace by applying
Gram--Schmidt to the projections of the ordered coordinate vectors,
discarding zero vectors. When an overlap vanishes, we take the
first nonzero coordinate to be positive.

Since $\|K(v,t)-D_I^0\|\le t$, we have $|\mu_s-s\cdot v|\le t$.
Consequently, on $B_I^c$,
\begin{equation}
 \min_{s'\ne s}|s'\cdot v-\mu_s|
 \ge\min_{s'\ne s}|(s'-s)\cdot v|-|s\cdot v-\mu_s|
 \ge\gamma^{k/2}-t.
\end{equation}
Projecting the eigenvalue equation onto the orthogonal complement of
$\ket{s}$, we obtain
\begin{equation}
 \begin{aligned}
 (\gamma^{k/2}-t)\|(\Id-\pr{s})U_I\ket{s}\|
 &\le\|(D_I^0-\mu_s)(\Id-\pr{s})U_I\ket{s}\|\\
 &=t\|(\Id-\pr{s})VU_I\ket{s}\|\le t.
 \end{aligned}
\end{equation}
Since $t\le\gamma^k$, it follows that
$\|(\Id-\pr{s})U_I\ket{s}\|\le2\gamma^{k/2}$. By our choice of phase,
\begin{equation}
 \|(U_I-\Id)\ket{s}\|^2
 =2(1-\bra{s}U_I\ket{s})
 \le 2(1-|\bra{s}U_I\ket{s}|^2)
 =2\|(\Id-\pr{s})U_I\ket{s}\|^2\le8\gamma^k.
\end{equation}
Bounding the operator norm on $\cK_m$ by the Hilbert--Schmidt norm, we conclude that
\begin{equation}\label{eq:rotation}
 \|U_I-\Id\|\le\left(\sum_s\|(U_I-\Id)\ket{s}\|^2\right)^{1/2}
 \le 3\cdot 2^{m/2}\gamma^{k/2}\le 3\gamma^{k/3}.
\end{equation}

We next show that $U=\prod_I U_I$ diagonalizes $H_n$, where the product
is over all word intervals. The order is immaterial. Indeed, rotations
on disjoint intervals commute, while for distinct intersecting intervals
we have, by \eqref{eq:nonoverlap},
\begin{equation}
 (U_I-\Id)(U_{I'}-\Id)=(U_I-\Id)P_IP_{I'}(U_{I'}-\Id)=0.
\end{equation}

Write $H_{\rm cl}$ for the field and Ising terms and put
$t_I=\gamma^{|I|}\xi_I$. Since the first and last letters of a word
are fixed, $U_I$ leaves the two boundary bonds unchanged. Thus,
\begin{equation}
 U_I^\dagger(H_{\rm cl}+t_IV_I)U_I=H_{\rm cl}+E_I,
 \qquad E_I=\sum_s(\mu_s-s\cdot v)\pr{w_m(s)}_I.
\end{equation}
In particular, $E_I$ is diagonal, supported in $I$, and
$\|E_I\|\le t_I\le\gamma^{|I|}$. For $I'\ne I$, $U_{I'}$ commutes
with both $E_I$ and $V_I$, by disjointness or \eqref{eq:nonoverlap}.

It follows by induction on the cardinality of any collection
$\mathcal A$ of word intervals that
\begin{equation}
 \left(\prod_{I\in\mathcal A}U_I\right)^\dagger
 H_n\left(\prod_{I\in\mathcal A}U_I\right)
 =H_{\rm cl}+\sum_{I\in\mathcal A} E_I+\sum_{I\notin\mathcal A}t_IV_I.
\end{equation}
Indeed, conjugating by the next rotation replaces its corresponding
summand $t_IV_I$ by $E_I$ and leaves all the other summands outside
$H_{\rm cl}$ unchanged. Taking all the word intervals, we obtain
\begin{equation}
 U^\dagger H_n U=H_{\rm cl}+\sum_I E_I.
\end{equation}

To obtain the decomposition of \cite[(1.8)--(1.9)]{DHH}, we
collect all terms whose intervals are contained in a given connected
component $B$ of $\mathcal R$ into a single diagonal operator $D_B$.
There are $|B|-j+1$ intervals of length $j$ in $B$, whence
\begin{equation}
 \|D_B\|\le\sum_{x\in B}h_x+\sum_{j=1}^{|B|}(|B|-j+1)\gamma^j
 \le\frac{|B|}{1-\gamma}.
\end{equation}
Of the remaining terms, we keep $h_xZ_x$ for $x\notin\mathcal R$
separate and group the others according to their intervals $I$ into
$D_I$. Since $\|D_I\|\le\gamma^{|I|}$, for every $0<c<1$ we have
\begin{equation}
 \sup_x\sum_{\substack{I\ni x\\I\not\subseteq\mathcal R}}
 \gamma^{-c|I|}\|D_I\|\le \sum_{j\ge1}j\gamma^{(1-c)j}.
\end{equation}

\subsection{Locality of the conjugations}\label{ssec:conjugations}
We now prove the locality estimate \cite[(1.6)--(1.7)]{DHH}.
Let $O$ be supported on an interval $S$. Since the rotations commute,
those indexed by intervals disjoint from $S$ cancel in both
$UOU^\dagger$ and $U^\dagger OU$. We call a word interval $I$ bad if
$B_I$ occurs and good otherwise.

Of the intervals meeting $S$, we first take those for which $I\subseteq S$
or $I$ is bad. Conjugating by the corresponding rotations preserves the
norm of $O$ and gives an observable supported on the interval
\begin{equation}
 S_* = S\cup\bigcup_{\substack{I\cap S\ne\varnothing\\ I\ {\rm bad}}}I,
 \qquad S_*\setminus S\subseteq\mathcal R.
\end{equation}
Let $\mathcal G$ consist of the remaining good intervals meeting $S$
and extending outside it. In either direction of conjugation, write
the action of the rotation on $I\in\mathcal G$ as $\mathrm{Id}+\Delta_I$.
For example,
\begin{equation}
 U_I^\dagger O U_I-O=(U_I^\dagger-\Id)O U_I+O(U_I-\Id).
\end{equation}
It follows from \eqref{eq:rotation} that in both cases
\begin{equation}\label{eq:conjugation-diff}
 \|\Delta_I\|_{\rm op\to op}\le 2\|U_I-\Id\|\le6\gamma^{|I|/3}.
\end{equation}

Expand $\prod_{I\in\mathcal G}(\mathrm{Id}+\Delta_I)$. The term
indexed by $\mathcal A\subseteq\mathcal G$ is supported on the interval
\begin{equation}
 J=S_*\cup\bigcup_{I\in\mathcal A}I,\qquad
 |(J\setminus S)\setminus\mathcal R|\le\sum_{I\in\mathcal A}|I|.
\end{equation}
Consequently, for $c=1/6$, we obtain from \eqref{eq:conjugation-diff}
\begin{equation}
 \gamma^{-c|(J\setminus S)\setminus\mathcal R|}
 \prod_{I\in\mathcal A}\|\Delta_I\|_{\rm op\to op}
 \le \prod_{I\in\mathcal A}6\gamma^{(1/3-c)|I|}
 =\prod_{I\in\mathcal A}6\gamma^{|I|/6}.
\end{equation}

Grouping terms with the same $J$, we obtain the expansions
\begin{equation}
 UOU^\dagger=\sum_{J\supseteq S}O_J,\qquad
 U^\dagger OU=\sum_{J\supseteq S}O'_J.
\end{equation}
Bounding the maximum by the sum and using that at most $2j$
intervals of length $j$ cross an endpoint of $S$, we find
\begin{equation}\label{eq:local-sum}
 \begin{aligned}
 \sum_{J\supseteq S}\gamma^{-c|(J\setminus S)\setminus\mathcal R|}
 \max\{\|O_J\|,\|O'_J\|\}
 &\le 2\|O\|\sum_{\mathcal A\subseteq\mathcal G}
    \prod_{I\in\mathcal A}6\gamma^{|I|/6}\\
 &= 2\|O\|\prod_{I\in\mathcal G}(1+6\gamma^{|I|/6})\\
 &\le 2\|O\|\exp\left(12\sum_{m\ge8}k_m\gamma^{k_m/6}\right).
 \end{aligned}
\end{equation}
All choices are measurable. Since $\gamma\le1/8$,
\begin{equation}\label{eq:k-sum}
 \sum_{m\ge8}k_m\gamma^{k_m/6}\le\sum_{m\ge8}k_m2^{-k_m/2}
 =2^{-21}\sum_{j\ge0}(42+4j)4^{-j}<3\cdot10^{-5}.
\end{equation}
Thus the right-hand side of \eqref{eq:local-sum} is at most
$2.001\|O\|$ uniformly in $S,n,\gamma$. This proves the remaining
locality assertion.

\subsection{Exponential decay of eigenstate correlations}\label{ssec:decay}
We could now proceed as in \cite[Corollary~2]{DHH}. The particular
form of $U$ allows us to obtain the stronger exponential bound
\eqref{eq:upper} directly. By simplicity, almost surely every eigenvector is of the form
$U\ket{\sigma}$ up to a phase. Only the rotations corresponding to
words in $\sigma$ act nontrivially on $\ket{\sigma}$. Since these words
are disjoint, $U\ket{\sigma}$ is a product over the words and the
remaining sites. Consequently, the covariance vanishes
unless one of the words meets both supports.

Suppose such a word occurs on $I$. Since $I$ contains the separating interval, there is
at most one such word. Setting $\psi=U\ket{\sigma}$ and undoing $U_I$, we obtain
a product in which no factor meets both supports. Thus,
$\Cov_{U_I^\dagger\psi}(A,B)=0$. Now for $O=A,B,AB$,
\begin{equation}
 \big|\ip{\psi}{O\psi}-\ip{U_I^\dagger\psi}{O U_I^\dagger\psi}\big|
 \le 2\|O\|\,\|(\Id-U_I^\dagger)\psi\|\le 2\|U_I-\Id\|.
\end{equation}
Since $A,B$ are contractions, the product of their expectations changes by
at most $4\|U_I-\Id\|$. Hence $|\Cov_\psi(A,B)|\le 6\|U_I-\Id\|$. On $B_I$
we simply use $|\Cov_\psi(A,B)|\le2$.

Fix a site $x$ in the separating interval. Summing over all word intervals
containing $x$, independently of which words occur in $\sigma$, we obtain almost surely
\begin{equation}\label{eq:unif-cov}
 \max_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|
 \le \sum_{\substack{m\ge8\\ k_m\ge d}}\ \sum_{\substack{I\ni x\\ |I|=k_m}}
 \big(2\Id_{B_I}+6\Id_{B_I^c}\|U_I-\Id\|\big).
\end{equation}
By \eqref{eq:bad-prob} and \eqref{eq:rotation}, the expectation of each summand is at most
$(2+6\cdot3)\gamma^{k_m/3}$. At most $k_m$ intervals of length $k_m$ contain $x$. Thus,
\begin{equation}
 \EE\max_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|
 \le 20\sum_{m\ge8:\,k_m\ge d} k_m\gamma^{k_m/3}
 \le 20\gamma^{d/6}\sum_{m\ge8} k_m 2^{-k_m/2}
 \le \gamma^{d/6},
\end{equation}
where we used $\gamma\le1/8$ and \eqref{eq:k-sum}.
This completes the proof of assertion (2) of Theorem~\ref{th:main}.

\enlargethispage{5pt}
\subsection{Interleaved supports}\label{rmk:interleaved}
We now explain the role of the hypothesis in \eqref{eq:upper} that
an interval separates the supports of $A$ and $B$.
For disjoint supports $S_A,S_B$, let $\mathcal P$ consist of pairs $x<y$
consecutive in $S_A\cup S_B$ and belonging to different supports. At
$\lambda=0$ we have
\begin{equation}\label{eq:interleaved-upper}
 \EE\max_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|
 \le \sum_{(x,y)\in\mathcal P}\gamma^{(y-x)/6}
\end{equation}
for contractions $A,B$. Indeed, every word meeting both supports
contains such a pair. In a given eigenvector, undo the rotations on
all such words, one at a time. Each tensor factor now meets at most
one support. Grouping the factors meeting $S_A$ together shows that
the covariance vanishes for arbitrary $A,B$.

If any of these words is bad, we bound the original covariance by
two. Otherwise we sum the changes as in Section~\ref{ssec:decay}.
In place of \eqref{eq:unif-cov}, we obtain
\begin{equation}
 \max_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|
 \le\sum_{(x,y)\in\mathcal P}\ \sum_{I\supseteq[x,y]}
 \big(2\Id_{B_I}+6\Id_{B_I^c}\|U_I-\Id\|\big),
\end{equation}
where the inner sum is over word intervals. For each $(x,y)$,
an interval contributing to this sum has length $k_m>y-x$, and
there are at most $k_m$ choices for its left endpoint. Thus the
contribution of this pair in expectation is at most
\begin{equation}
 20\sum_{m\ge8:\,k_m>y-x}k_m\gamma^{k_m/3}
 \le\gamma^{(y-x)/6}\,20\sum_{m\ge8}k_m\gamma^{k_m/6}
 \le\gamma^{(y-x)/6}.
\end{equation}

One cannot replace the sum in \eqref{eq:interleaved-upper} by a
function of $\operatorname{dist}(S_A,S_B)$ tending to zero at infinity,
uniformly in the cardinalities of the supports.

In fact, the following example works for every fixed $\lambda\in[0,1]$. Fix integers
$d\ge1$ and $m\ge8$ with $4m-4\ge d$, and set $k=k_m$. Place $M=\lfloor
n/(k+d)\rfloor$ intervals $I_i$ of length $k$ in the chain starting at
$b_i=1+(i-1)(k+d)$. Set
\begin{equation}
 x_i=b_i+5,\quad y_i=b_i+4m+2,\qquad
 A_n=\prod_{i=1}^M Z_{x_i},\qquad B_n=\prod_{i=1}^M Z_{y_i}.
\end{equation}
Then $y_i-x_i=4m-3$ and $x_{i+1}-y_i=d+13$, so the supports have distance at
least $d+1$. Writing $\mathcal E_n^{(0)}$ for the neutral eigenbasis when $n$
is even, we have
\begin{equation}
 \lim_{n\to\infty}\EE\max_{\psi\in\mathcal E_n}|\Cov_\psi(A_n,B_n)|
 =\lim_{\substack{n\to\infty\\ n\ {\rm even}}}
 \EE\max_{\psi\in\mathcal E_n^{(0)}}|\Cov_\psi(A_n,B_n)|=1.
\end{equation}

Indeed, fix $0<q<1/8$. In each $I_i$ impose $\xi_{I_i}\ge1/2$ and the field
event in \eqref{eq:event}. The events are independent and each has probability
at least $p_q=\tfrac12(q\gamma^k/(4m))^m$. On a successful interval, the sites
$x_i,y_i$ carry $s_1,-s_m$ in \eqref{eq:word}. By \eqref{eq:signs} and
\eqref{eq:pq},
\begin{equation}
 P_0 Z_{x_i}P_0=P_0 Z_{y_i}P_0=0,\qquad Z_{x_i}Z_{y_i}P_0=-P_0.
\end{equation}
Let $\phi$ be a normalized eigenvector corresponding to one of the
two central levels. By Lemma~\ref{lem:split},
$\|(\Id-P_0)\phi\|\le2q$. Writing $\phi_0=P_0\phi/\|P_0\phi\|$,
we have, for $z=x_i,y_i$,
\begin{equation}
 \begin{aligned}
 |\ip{\phi}{Z_z\phi}|
 &=\big|\tr\big(Z_z(\pr{\phi}-\pr{\phi_0})\big)\big|\\
 &\le \|\pr{\phi}-\pr{\phi_0}\|_1=2\|(\Id-P_0)\phi\|\le4q,
 \end{aligned}
\end{equation}
where $\|\cdot\|_1$ denotes the trace norm. Since $Z_{x_i}Z_{y_i}$
acts as $-\Id$ on the range of $P_0$ and preserves its orthogonal
complement, we obtain
\begin{equation}
 \begin{aligned}
 \Cov_\phi(Z_{x_i},Z_{y_i})
 &\le-\|P_0\phi\|^2+\|(\Id-P_0)\phi\|^2+(4q)^2\\
 &=-1+2\|(\Id-P_0)\phi\|^2+(4q)^2\le -1+24q^2.
 \end{aligned}
\end{equation}

We now tensor $\phi$ with the alternating configuration $((-1)^x)_{x\notin
I_i}$ outside the interval. By nonoverlap and alternation, the only word is on
$I_i$. Each term in \eqref{eq:bridge} requires two words and therefore
annihilates this vector. The boundary bonds act by scalars, so the vector is an
eigenvector for every $\lambda$. When $n$ is even it is neutral, since $k$ is
even and each word is neutral. All the other factors in $A_n,B_n$ act by signs.
By almost sure simplicity at each fixed $\lambda$, either expected maximum,
when defined, is at least
\begin{equation}
 \big(1-(1-p_q)^M\big)(1-24q^2).
\end{equation}
The observables are independent of $q$ and of the disorder. Letting
$n\to\infty$ and then $q\downarrow0$ gives the lower bound one in both limits.
The upper bound follows from Cauchy--Schwarz.

\section{Long-distance correlations and the obstruction\texorpdfstring{\\}{ }to
quasi-local diagonalization at \texorpdfstring{$\lambda>0$}{\unichar{955} >
0}}\label{sec:proof}

In the proof of \eqref{eq:upper}, the covariance vanished unless a
single word met both supports. For $\lambda>0$, we will see that
coupling two distant words by \eqref{eq:bridge} can produce a
correlation of order one between observables supported on the
respective words. We use this fact to prove assertion (3) of
Theorem~\ref{th:main} and Proposition~\ref{prop:obstruction}.

\subsection{A pair of resonant intervals}\label{ssec:two}
Fix $r\in\mathcal D_m$, $2^{14-3r}\le\lambda\le1$ and $k=k_m$. Take $I_L,I_R$
of length $k$ starting at $x-9$ and $x+r-9$. Let $F$ be their convex hull in
the chain. We want to isolate the interaction \eqref{eq:bridge} associated
with $F$. One could simply prescribe an alternating configuration on
the complement of $I_L\cup I_R$, thereby preventing any further word
from occurring. This would suffice for a lower bound on the
\emph{maximum} of the correlation. To obtain a bound on its
\emph{average} uniform in the size of the chain, we instead exclude
only those additional words that can couple directly to one of the
two prescribed words.

More precisely, let $\mathcal T$ consist of the length-$k$
subintervals of $[1,n]$ disjoint from $I_L\cup I_R$ whose starts
differ in absolute value from either selected start by an element of
$\mathcal D_m$. There are two choices of the selected start and two
directions, so $|\mathcal T|\le4|\mathcal D_m|=4\cdot2^m$. On the
$N=n-2k$ remaining spins, put
\begin{equation}
 \mathcal F=\bigcap_{I\in\mathcal T}\ker P_I.
\end{equation}
Each $P_I$ has rank $2^m2^{N-k}$ on these spins. Consequently,
\begin{equation}\label{eq:free-exterior}
 2^{-N}\dim\mathcal F
 \ge1-2^{-N}\sum_{I\in\mathcal T}\operatorname{rank} P_I
 \ge1-4\cdot2^m\,2^{m-k}\ge\tfrac12.
\end{equation}

For even $n$, we claim that the same fraction $1/2$ is available in
the neutral sector of the remaining spins. Indeed, as every word is
neutral, each $P_I$ excludes a fraction
\begin{equation}
 \begin{aligned}
 2^m\frac{\binom{N-k}{(N-k)/2}}{\binom{N}{N/2}}
 &=2^{m-k}\prod_{i=0}^{k/2-1}\frac{N-2i}{N-2i-1}\\
 &\le 2^{m-k}\prod_{i=0}^{k/2-1}\frac{N-2i}{N-2i-2}
 =2^{m-k}\frac{N}{N-k}\le 2^{m-k+1}.
 \end{aligned}
\end{equation}
For the last inequality, we used $N\ge r-k\ge2k$, since
$2^m\ge3k$ for $m\ge8$. Summing over $\mathcal T$, we exclude
at most a fraction $4\cdot2^m\,2^{m-k+1}\le1/2$, as claimed.

Since all the word projections commute with $H_n$, the subspace
$\cK_m^{\otimes2}\otimes\mathcal F$ is invariant. Consider a term
of the form \eqref{eq:bridge} with one end equal to $I_L$. If the
other end intersects $I_R$ but is different from $I_R$, the term
vanishes by the nonoverlap property. If it is disjoint from $I_R$,
the term vanishes by the definition of $\mathcal F$. Arguing in the
same way for $I_R$, we conclude that the restriction of $H_n$ to
this subspace is
\begin{align}
 &G\otimes\Id+\Id\otimes H_{\rm rest},\label{eq:two}\\
 &G=K(v_L,t_L)\otimes\Id+\Id\otimes K(v_R,t_R)+u\pr{\Omega_m},
 \qquad u=\lambda\gamma^{k+r}\xi_F.\label{eq:G}
\end{align}
Put $T=\gamma^k$ and $q=2^{-12}\gamma^8$. Impose \eqref{eq:event} on both
words, together with
\begin{equation}\label{eq:amplitudes}
 \xi_{I_L}\in[3/4,1],\qquad
 \xi_{I_R}\in[1/4,3/8],\qquad
 \xi_F\in[1/2,1].
\end{equation}
Conditionally on the $\xi$'s, the two field restrictions are
independent. It follows from \eqref{eq:event} that the probability
of the joint event is at least
\begin{equation}\label{eq:pairprob}
 \frac14\cdot\frac18\cdot\frac12\left(\frac{qT}{4m}\right)^{2m}
 =2^{-6}\left(\frac{qT}{4m}\right)^{2m}.
\end{equation}

We claim that the operator $G$ in \eqref{eq:G} has a normalized
eigenvector $\phi$ close to $\Omega_m$. The reason for imposing
different conditions on the first two amplitudes in
\eqref{eq:amplitudes} is to prevent the cancellation of a noncentral
eigenvalue of the first matrix in \eqref{eq:G} with one of the
second. More precisely, set
\begin{equation}
 G_0=G-u\pr{\Omega_m},\qquad
 P=P_L\otimes P_R,\qquad P_*=P_0\otimes P_0,
\end{equation}
where $P_L,P_R$ are the projections of Lemma~\ref{lem:split}.
Applying the lemma to each factor gives
\begin{equation}\label{eq:P}
 \begin{aligned}
 \|P-P_*\|&\le \|(P_L-P_0)\otimes P_R\|+\|P_0\otimes(P_R-P_0)\|\le4q,\\
 \|G_0P\|&\le\|K(v_L,t_L)P_L\|+\|K(v_R,t_R)P_R\|
 \le(t_L+t_R)q^D\le2Tq^D.
 \end{aligned}
\end{equation}

On the orthogonal complement of the range of $P$, the eigenvalues
of $G_0$ are sums of two levels, at least one of which is noncentral.
If both are noncentral, the modulus of the sum is at least
\begin{equation}
 (t_L-qT)-(t_R+qT)\ge (3/8-2q)T\ge T/8.
\end{equation}
If only one is noncentral, the corresponding lower bound is
$T/4-qT-Tq^D\ge T/8$.

The four eigenvalues of $G_0$ on the range of $P$ are much
smaller in absolute value than $u$, as we verify momentarily. We
therefore replace them by zero and replace $\Omega_m$ in the interaction by its
normalized projection onto this four-dimensional space. More precisely, setting
$\Omega=\Omega_m$ and $\omega=P\Omega/\|P\Omega\|$, we compare $G$
with the operator
\begin{equation}
 G_*=(1-P)G_0(1-P)+u\pr{\omega}.
\end{equation}
Since $P_*\Omega=\Omega$, it follows from \eqref{eq:P} that
\begin{equation}
 \|\pr{\Omega}-\pr{\omega}\|
 =\sqrt{1-|\ip{\omega}{\Omega}|^2}
 =\|(\Id-P)\Omega\|\le4q.
\end{equation}
Moreover, $P$ commutes with $G_0$, so that
\begin{equation}
 G-G_*=PG_0P+u(\pr{\Omega}-\pr{\omega}).
\end{equation}
By \eqref{eq:amplitudes}, $\lambda\gamma^rT/2\le u\le\gamma^rT\le T/16$.
Consequently,
\begin{equation}\label{eq:pert}
 \frac{\|G-G_*\|}{u}
 \le \frac{2Tq^D}{u}+4q
 \le \frac4\lambda\,2^{-12D}\gamma^{8D-r}+4q\le5q.
\end{equation}
Indeed, $r<4D$, so $8D-r\ge8$ and
$2^{14-12D}\le2^{14-3r}\le\lambda$. Thus
$\frac4\lambda\,2^{-12D}\gamma^{8D-r}\le 2^{-12}\gamma^8=q$.

On the range of $P$, the eigenvalues of $G_*$ are $0,0,0,u$. On its
orthogonal complement, they have modulus at least $T/8\ge2u$.
In particular, $u$ is simple and at distance at least $u$ from the
remaining spectrum. By \eqref{eq:pert}, $G$ has an eigenvalue $\mu$
with $|\mu-u|\le5qu$. Let $\phi$ be a corresponding normalized eigenvector.
Projecting $(G_*-\mu)\phi=(G_*-G)\phi$ onto $\omega^\perp$, we obtain
\begin{equation}
 (1-5q)u\|(\Id-\pr{\omega})\phi\|
 \le\|(G_*-\mu)(\Id-\pr{\omega})\phi\|
 \le \|G_*-G\|\le5qu.
\end{equation}
Choosing the phase of $\phi$ so that $\ip{\omega}{\phi}\ge0$ and
recalling that $\ip{\Omega}{\omega}=\|P\Omega\|$, we conclude that
\begin{equation}\label{eq:close}
 \begin{aligned}
 \|\phi-\Omega\|&\le\|\phi-\omega\|+\|\omega-\Omega\|\\
 &\le\sqrt{2}\big(\|(\Id-\pr{\omega})\phi\|+\|(\Id-P)\Omega\|\big)
 \le\sqrt2\left(\frac{5q}{1-5q}+4q\right)<\frac1{32}.
 \end{aligned}
\end{equation}

\subsection{A lower bound for the eigenstate average}\label{ssec:two-site}
Let $A=J_x$ and $B=J_{x+r}$. Since the two words start at $x-9$
and $x+r-9$, respectively, these observables act on the pairs
$(s_2,-s_2)$. The sign vectors $s^1$ and $s^D$ differ only in their
second coordinate. Thus, by \eqref{eq:pq} and \eqref{eq:J}, on the
indicated pair we have
\begin{equation}
 Jp_1=\frac{\ii}{\sqrt2}(\ket{s^D}-\ket{-s^D})=\ii q_D,\qquad
 Jq_D=-\frac{\ii}{\sqrt2}(\ket{s^1}+\ket{-s^1})=-\ii p_1.
\end{equation}
In particular, $AB\Omega=-\Omega$, while $A\Omega$ and $B\Omega$
are orthogonal to $\Omega$. By \eqref{eq:close}, replacing $\Omega$
by $\phi$ changes each of the three expectations by at most
$2\|\phi-\Omega\|<1/16$. Hence,
\begin{equation}
 |\Cov_\phi(A,B)|\ge |\ip{\phi}{AB\phi}|-
 |\ip{\phi}{A\phi}|\,|\ip{\phi}{B\phi}|
 \ge1-\frac1{16}-\frac1{16^2}\ge\frac12.
\end{equation}

By \eqref{eq:two}, tensoring $\phi$ with each element of an
orthonormal eigenbasis of $H_{\rm rest}$ on $\mathcal F$ gives
$\dim\mathcal F$ eigenvectors of $H_n$ with the same covariance.
By simplicity, these eigenvectors belong, up to phases, to
$\mathcal E_n$ almost surely. Thus, on the event of
Section~\ref{ssec:two}, we have by \eqref{eq:free-exterior}
\begin{equation}
 \frac1{|\mathcal E_n|}\sum_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|
 \ge\frac12\frac{\dim\mathcal F}{2^n}
 \ge\frac12\frac{2^{N-1}}{2^n}=2^{-2k-2}.
\end{equation}
For even $n$, we use the neutral sector of the remaining spins.
Since $2^{-\ell}\binom{\ell}{\ell/2}$ decreases with even $\ell$,
\begin{equation}
 \frac1{|\mathcal E_n^{(0)}|}
 \sum_{\psi\in\mathcal E_n^{(0)}}|\Cov_\psi(A,B)|
 \ge\frac12\frac{\binom{N}{N/2}}{2\binom{n}{n/2}}
 \ge\frac14\,2^{N-n}=2^{-2k-2}.
\end{equation}
Taking expectations and using \eqref{eq:pairprob}, we obtain in
either case the lower bound
\begin{equation}\label{eq:expectationlower}
 2^{-2k-2}\,2^{-6}\left(\frac{qT}{4m}\right)^{2m}.
\end{equation}
Substituting $q=2^{-12}\gamma^8$ and $T=\gamma^k$, we see that
the negative logarithm of \eqref{eq:expectationlower} is
\begin{equation}
 \begin{aligned}
 &(2k+8)\log 2+2m\big(12\log 2+\log(4m)+(k+8)|\log\gamma|\big)\\
 &\qquad\le \tfrac{25}{2}(1+|\log\gamma|)m^2
 \le 27(1+|\log\gamma|)(\log r)^2,
 \end{aligned}
\end{equation}
where we used $8\le m\le\log_2 r$, $k+8\le25m/4$ and
$\log(4m)\le m/2$. This proves \eqref{eq:corr} and completes the proof
of Theorem~\ref{th:main}.

For $0<\lambda<2^{14-3r}$, we may decrease $q$ so that the
comparison in \eqref{eq:pert} still holds. Indeed, it suffices that
$4q^{D-1}\le\lambda\gamma^r$, and we have just verified this
inequality at $\lambda=2^{14-3r}$. Replacing $q$ by
$q(\lambda 2^{3r-14})^{1/(D-1)}$ therefore gives \eqref{eq:corr}
with the additional factor $(\lambda 2^{3r-14})^{2m/(D-1)}$ on
the right, by \eqref{eq:expectationlower}.

A diagonal alternative is $Z_{a_1}Z_{a_2}$ on each word. Its eigenvalues on
$p_1$ and $q_D$ are $+1$ and $-1$, so the covariance in $\Omega$ is then $+1$.

\subsection{The cost of quasi-local diagonalization}\label{ssec:proof-obstruction}
We turn to the proof of Proposition~\ref{prop:obstruction}. The lower
bound \eqref{eq:corr} involves an average over the disorder. To estimate
the cost of diagonalizing $H_n$, we return to the event on which we
obtained this bound.
Set
\begin{equation}
 x=10,\qquad r=n-4\lceil\log_2 n\rceil-10,\qquad
 k=4\lfloor\log_2 r\rfloor+10.
\end{equation}
For $n$ sufficiently large, $2^{14-3r}\le\lambda$, $I_L$ starts at
$1$, and $I_R$ ends at $r+k\le n$. Write $D_n$ for the interval
strictly between $I_L$ and $I_R$. Since $|D_n|=r-k$, only
$O(\log n)$ sites lie outside $D_n$.

Let $E_n$ be the event that \eqref{eq:amplitudes} and both field
restrictions in \eqref{eq:event} hold. By \eqref{eq:pairprob} and
the estimate following \eqref{eq:expectationlower}, we have,
with $b=27(1+|\log\gamma|)$,
\begin{equation}\label{eq:rare}
 \PP(E_n)\ge e^{-b(\log n)^2},\qquad
 \max_{\psi\in\mathcal E_n}|\Cov_\psi(J_x,J_{x+r})|\ge\tfrac12
 \quad\text{almost surely on }E_n.
\end{equation}
Here we need only one eigenvector with a large correlation.
The important point is that $E_n$ imposes no condition on the
disorder internal to $D_n$.

\pagebreak[3]
By simplicity, almost surely every eigenvector is of the form
$U\ket{\sigma}$ up to a phase. As in \cite[Section~20.5]{DHH}, we pass to
the product state
$\ket{\sigma}$ and expand the two conjugated observables using
\eqref{eq:local}. We obtain
\begin{equation}
 \begin{aligned}
 \Cov_{U\ket{\sigma}}(J_x,J_{x+r})
 &=\Cov_{\ket{\sigma}}(U^\dagger J_xU,U^\dagger J_{x+r}U)\\
 &=\sum_{\substack{I\supseteq S_x,\ I'\supseteq S_{x+r}\\
                  I\cap I'\ne\varnothing}}
   \Cov_{\ket{\sigma}}(A_{x,I},A_{x+r,I'}),
 \end{aligned}
\end{equation}
where we have used that terms with disjoint supports have zero
covariance in a product state.

For each pair of intervals in the last sum,
\begin{equation}
 D_n\subseteq(I\setminus S_x)\cup(I'\setminus S_{x+r}),
 \qquad
 \ell_n(D_n)\le\ell_n(I\setminus S_x)+\ell_n(I'\setminus S_{x+r}).
\end{equation}
Bounding each covariance by twice the product of the norms and then
dropping the restriction that the intervals intersect, we find
\begin{equation}
 \begin{aligned}
 &\gamma^{-c\ell_n(D_n)}
 \big|\Cov_{U\ket{\sigma}}(J_x,J_{x+r})\big|\\
 &\qquad\le 2\left(\sum_{I\supseteq S_x}
 \gamma^{-c\ell_n(I\setminus S_x)}\|A_{x,I}\|\right)
 \left(\sum_{I'\supseteq S_{x+r}}
 \gamma^{-c\ell_n(I'\setminus S_{x+r})}\|A_{x+r,I'}\|\right)
 \le 2 C_n^2.
 \end{aligned}
\end{equation}
Taking the maximum over $\sigma$ and using \eqref{eq:rare} gives
\begin{equation}\label{eq:force}
 \tfrac12\le 2 C_n^2\gamma^{c\ell_n(D_n)}
 \quad\text{almost surely on }E_n.
\end{equation}

We are thus led to compare $\EE[\ell_n(D_n)\mid E_n]$ with
$\EE\ell_n([1,n])$. The random set $\mathcal R_n\cap D_n$ need
not be independent of $E_n$, since an interval meeting $D_n$ may
also meet one of the two words. Consider first the union
\begin{equation}
 \mathcal R_n^{\rm int}\defeq
 \bigcup_{\substack{I\subseteq D_n\\ B_I\ {\rm occurs}}}I.
\end{equation}
By the measurability assumption in \eqref{eq:cover}, this union
depends only on the $h_x$ for $x\in D_n$ and the $\xi_J$ for
$J\subseteq D_n$. It is therefore independent of $E_n$. In
particular, although $F$ contains $D_n$, the variable $\xi_F$
in \eqref{eq:amplitudes} is independent of all these variables.

To estimate the contribution of the remaining intervals, delete
$h=\lceil A(\log n)^{2/\alpha}\rceil$ sites at each end of $D_n$
and denote the resulting interval by $Q_n$. Set
\begin{equation}
 X_n=\{Q_n\cap(\mathcal R_n\setminus\mathcal R_n^{\rm int})
 \ne\varnothing\},\qquad Y_n=|Q_n\setminus\mathcal R_n^{\rm int}|.
\end{equation}
Every interval meeting $Q_n$ and extending outside $D_n$ has length
at least $h$. Thus, by \eqref{eq:cover} and \eqref{eq:rare},
\begin{equation}\label{eq:intrusion}
 \begin{aligned}
 \PP(X_n\mid E_n)
 &\le \frac1{\PP(E_n)}\sum_{\substack{I\cap Q_n\ne\varnothing\\ I\not\subseteq D_n}}
 \PP(B_I)\le\frac{n^2\gamma^{ch^\alpha}}{\PP(E_n)}\\
 &\le\exp\left(2\log n+(b-c|\log\gamma| A^\alpha)(\log n)^2\right)
 \le e^{-(\log n)^2},
 \end{aligned}
\end{equation}
provided $c|\log\gamma|A^\alpha\ge b+3$ and $n$ is sufficiently large.

On $X_n^c$, we have $\ell_n(Q_n)=Y_n$, while always $\ell_n(Q_n)\le Y_n\le n$.
Using the independence of $Y_n$ and $E_n$, we obtain
\begin{equation}\label{eq:conditional-mean}
 \begin{aligned}
 \EE[\ell_n(D_n)\mid E_n]
 &\ge \EE[Y_n\mid E_n]-n\PP(X_n\mid E_n)\\
 &\ge \EE Y_n-ne^{-(\log n)^2}\\
 &\ge \EE\ell_n([1,n])-|[1,n]\setminus Q_n|-ne^{-(\log n)^2}\\
 &\ge \EE\ell_n([1,n])-O(h).
 \end{aligned}
\end{equation}

Finally, let $0<p<\infty$. By \eqref{eq:force} and Jensen's
inequality under the conditional law given $E_n$,
\begin{equation}
 \begin{aligned}
 \EE C_n^p
 &\ge 2^{-p}\PP(E_n)\,\EE\left[
 \left.\exp\left(\frac{pc|\log\gamma|}{2}\ell_n(D_n)\right)\right|E_n\right]\\
 &\ge 2^{-p}\PP(E_n)
 \exp\left(\frac{pc|\log\gamma|}{2}\EE[\ell_n(D_n)\mid E_n]\right).
 \end{aligned}
\end{equation}
Taking logarithms, dividing by $p$ and using \eqref{eq:rare}
and \eqref{eq:conditional-mean}, we conclude that
\begin{equation}
 \begin{aligned}
 \log\|C_n\|_{L^p}
 &\ge\frac1p\log\PP(E_n)-\log2+
       \frac{c|\log\gamma|}{2}\EE[\ell_n(D_n)\mid E_n]\\
 &\ge\frac{c|\log\gamma|}{2}\EE\ell_n([1,n])
       -\frac{b}{p}(\log n)^2-O(h).
 \end{aligned}
\end{equation}
Since $\alpha<1$, this proves \eqref{eq:cost} for $0<p<\infty$.
The case $p=\infty$ follows, e.g.,
from $\|C_n\|_{L^\infty}\ge\|C_n\|_{L^1}$. For the finitely many smaller
$n\ge2$ we may increase the implicit constant, since \eqref{eq:local} gives
$C_n\ge\|J_x\|=1$.

If $C_n\le C$ almost surely, then for $n\ge n_0(c,\alpha,\gamma,\lambda)$,
uniformly in $C$,
\begin{equation}
 \PP\left(\ell_n(Q_n)>\frac{2\log(2C)}{c|\log\gamma|}\right)
 \le e^{-(\log n)^2}.
\end{equation}
Indeed, let $s$ be the displayed threshold. On $E_n\setminus X_n$,
\eqref{eq:force} gives $Y_n=\ell_n(Q_n)\le\ell_n(D_n)\le s$.
Thus, by independence and \eqref{eq:intrusion},
\begin{equation}
 \PP(\ell_n(Q_n)>s)\le\PP(Y_n>s)=\PP(Y_n>s\mid E_n)\le\PP(X_n\mid E_n).
\end{equation}

\begin{remark}\label{rmk:conditioning}
Conditioning on $E_n$ can increase the expected number of covered sites in
$D_n$ by order $(\log n)^{2/\alpha}$. Let $E_n^-$ be the event that
$\xi_{I_L}\ge3/4$ and the field restriction in \eqref{eq:event} holds on $I_L$.
By the upper bound on the conditional densities in
Section~\ref{ssec:fields},
\begin{equation}
 \PP(E_n^-)\le \left(\frac{qT}{2m}\right)^m\le e^{-b_0(\log n)^2}
\end{equation}
for some $b_0>0$, since $T=\gamma^{4m+10}$ and $m\sim\log_2 n$.
Take $L=\lfloor a(\log n)^{2/\alpha}\rfloor$ with
$0<c|\log\gamma|a^\alpha<b_0$. For large $n$, $k<L<r$, so
$E_n^-$ is measurable with respect to the disorder in $[1,L]$ and
\begin{equation}
 \PP(E_n^-)\le e^{-b_0(\log n)^2}\le\gamma^{cL^\alpha}.
\end{equation}
We may therefore take $B_{[1,L]}=E_n^-$ and all other events empty
in \eqref{eq:cover}. Since $E_n\subseteq E_n^-$, we have
\begin{equation}
 \EE|\mathcal R_n|=L\PP(E_n^-)=o(1),\qquad
 \EE[|D_n\cap\mathcal R_n|\mid E_n]=L-k.
\end{equation}
Whether the remainder in \eqref{eq:cost} itself is optimal is a
separate question.
\end{remark}

\section{Further properties of the examples}\label{sec:further}

\subsection{Spin memory and magnetization transfer}\label{sec:memory}
The failure of stretched exponential decay in \eqref{eq:corr}
is compatible with strong restrictions on the dynamics. We give two
such estimates, valid for the entire family. The first bounds the
infinite-temperature autocorrelation of a spin
from below. The second bounds the net magnetization transferred across
a cut. Let $\tau_t(O)=e^{\ii t
H_n}Oe^{-\ii t H_n}$ and $M_b=\sum_{x\le b}Z_x$. For every realization of the
disorder, $t\in\R$, $1\le x\le n$, and $1\le b<n$, we have
\begin{align}
 2^{-n}\tr(\tau_t(Z_x)Z_x)&\ge1-2\sum_{m\ge8} k_m2^{m-k_m},\label{eq:mem}\\
 \|\tau_t(M_b)-M_b\|&\le2.\label{eq:cut}
\end{align}
To prove \eqref{eq:mem}, set $P_x=\sum_{I\ni x}P_I$, where the sum
runs over the word intervals containing $x$. By \eqref{eq:nonoverlap},
$P_x$ is an orthogonal projection. It commutes with both $Z_x$ and $H_n$.
On the range of $\Id-P_x$, every term that could change the spin at
$x$ vanishes. In particular, $Z_x(\Id-P_x)$ is conserved. Hence,
\begin{equation}
 \begin{aligned}
 \tr(\tau_t(Z_x)Z_x)
 &=\tr(\Id-P_x)+\tr(P_x\tau_t(Z_x)Z_xP_x)\\
 &\ge\tr(\Id-P_x)-\tr P_x=2^n-2\tr P_x,
 \end{aligned}
\end{equation}
since the second trace is real by cyclicity and
$\|\tau_t(Z_x)Z_x\|=1$. Counting the spin configurations
with a word on $I$, we obtain
\begin{equation}
 2^{-n}\tr P_x
 =\sum_{m\ge8}\ \sum_{\substack{I\ni x\\ |I|=k_m}}
 2^{-n}2^m2^{n-k_m}\le\sum_{m\ge8}k_m2^{m-k_m},
\end{equation}
which proves \eqref{eq:mem}. For a lower bound on the corresponding
time average in a dipole-conserving chain, see \cite[(4)]{Sala}.

For \eqref{eq:cut}, decompose $\cH_n$ into the common eigenspaces of all
word projections. On each such space, the spins outside the occurring
words are conserved. Inside each word, the only variable signs come in
adjacent opposite pairs. Each pair lying entirely to the left of the
cut contributes zero to $M_b$. At most one pair is split by the cut.
If there is no such pair, $M_b$ is conserved on this space. Otherwise
the split pair occupies $[b,b+1]$, so on this space
\begin{equation}
 \|\tau_t(M_b)-M_b\|=\|\tau_t(Z_b)-Z_b\|\le2.
\end{equation}
Taking the maximum over the common eigenspaces gives \eqref{eq:cut}.

Counting each up spin as one particle, we see from conservation of
the total magnetization and \eqref{eq:cut} that the maximal net
charge transfer across any cut, in the sense of Jiang, Surace, and
Motrunich \cite[(3)]{JSM}, is at most one.

Thus, persistent local memory and bounded magnetization transfer
coexist with the failure of stretched exponential clustering. Estimates
\eqref{eq:mem}--\eqref{eq:cut} concern spin observables.
As regards energy transport, De Roeck, Giacomin, Huveneers, and
Pro\'sniak \cite[Theorem~2]{DGHP} ruled out normal heat conduction
at strong disorder without assuming limited level attraction.
Indeed, conditionally on the $\xi_I$, \eqref{eq:H} is of the form
\cite[(2.2)]{DGHP} with $\kappa_x=0$, $2\gamma$ in place of their
$\gamma$, and $\xi_I W_I$ in place of their $W_I$. Their estimate
on the heat current for a chain coupled to two baths leaves open
the possibility of slower energy transport.

\subsection{Interactions with faster decay}\label{sec:rapid}
To conclude, we describe two variants of the construction which further
restrict the interactions. First, given any integer $R\ge1$, we can require the
interactions
at $\lambda=0$ and $\lambda>0$ to coincide on all intervals of
length at most $R$. It suffices to omit \eqref{eq:bridge} at those
lengths. The proof of \eqref{eq:corr} is unchanged as soon as $k+r>R$.

Second, one might wonder whether our construction relies on
the exponential decay in \eqref{eq:H} being sufficiently slow.
We show that there is a single family of interactions for which,
simultaneously for every $p>0$,
\begin{equation}
 \lim_{\ell\to\infty}e^{\ell^p}\sup_{\lambda\in[0,1]}\|W_\ell(\lambda)\|=0.
\end{equation}
For this family, the right-hand sides of \eqref{eq:exp} and \eqref{eq:corr} are
replaced, for $s=n$ and $s=r$, respectively, by
\begin{equation}\label{eq:slower}
 \exp\!\left[-\exp\!\left(C(\log\log s)^2\right)\right]
\end{equation}
for sufficiently large $s$ at fixed parameters, with $\lambda>0$ in the case of
\eqref{eq:corr}. This still rules out every stretched exponential upper bound,
since $\exp(C(\log\log s)^2)=o(s^\alpha)$ for each $\alpha>0$. The margin in
\eqref{eq:corr} now uses $k=4\lfloor\log_2 r\rfloor^2+10$.

\pagebreak[3]
The idea is to increase the length of a word relative to the
distance at which two such words interact. More precisely, we keep
only the words indexed by $m=j^2$, $j\ge12$, and assign to them
the distances $2^j\le r<2^{j+1}$. These distances exceed $k_m$, and the corresponding sets
of interaction lengths remain disjoint as $j$ varies. Multiply both interaction
rules in Section~\ref{ssec:words} at length $\ell>2$ by
\begin{equation}
 w_\ell=\exp\!\left[-\exp\!\left((\log\ell)^2\right)\right].
\end{equation}
The probability estimate \eqref{eq:event} now uses $T=\gamma^k w_k$,
where $k=4j^2+10$. For the spacing bound, take $j=\lceil\log_2 n\rceil$.
For large $n$, $k\le n$, no interaction joining this word to another
fits in the chain, and $D=2^{j^2-1}\ge n/2$. Thus the proof of
Section~\ref{ssec:one} applies with the new $T$.

For the correlation bound, take $j=\lfloor\log_2 r\rfloor$. There
are at most $4\cdot2^j$ intervals to exclude in
Section~\ref{ssec:two}, so the estimates on the dimension of
$\mathcal F$ still hold. It remains to check that the coupling, small
as it is, still dominates the two splittings. On the event
\eqref{eq:amplitudes}, we have
\begin{equation}
 \tfrac12\lambda\gamma^{k+r}w_{k+r}\le u
 =\lambda\gamma^{k+r}w_{k+r}\xi_F\le\gamma^r T\le T/16.
\end{equation}
Moreover,
\begin{equation}
 \begin{aligned}
 \log\frac{T}{u}
 &\le \log(2/\lambda)+r|\log\gamma|+\log\frac{w_k}{w_{k+r}}\\
 &\le \log(2/\lambda)+r|\log\gamma|+\exp\big((\log(k+r))^2\big).
 \end{aligned}
\end{equation}
Since $\log(k+r)=j\log2+O(1)$ and $\log D=(j^2-1)\log2$,
\begin{equation}
 \frac{\exp\big((\log(k+r))^2\big)}{D}
 =\exp\big(-j^2\log2\,(1-\log2)+O(j)\big)\longrightarrow0.
\end{equation}
It follows that $\log(T/u)=o(D)$ at fixed $\lambda,\gamma$. Hence
$2Tq^D/u=2\exp(D\log q+o(D))\to0$, and the bound
$\|G-G_*\|/u\le5q$ in \eqref{eq:pert} holds for large $j$.

In both proofs, we have $|\log T|=k|\log\gamma|+e^{(\log k)^2}$.
Thus the negative logarithm of the lower bound, including the
eigenstate fraction when applicable, is at most
\begin{equation}
 C\big[k+m\big(1+|\log q|+\log m+k|\log\gamma|+e^{(\log k)^2}\big)\big].
\end{equation}
Here $m=j^2$ and $\log k=2\log\log s+O(1)$ for $s=n$ or $s=r$.
Taking one more logarithm gives an upper bound of
$4(\log\log s)^2+O(\log\log s)$. This proves \eqref{eq:slower} with
any fixed $C>4$ for sufficiently large $s$.

The same proof of Proposition~\ref{prop:obstruction} applies with
$r=n-4\lceil\log_2 n\rceil^2-10$. More precisely, take
$f_n=\exp(5(\log\log n)^2)$, so that $\PP(E_n)\ge e^{-f_n}$
for large $n$. For $h=\lceil A f_n^{1/\alpha}\rceil$, the estimate
\eqref{eq:intrusion} becomes
\begin{equation}
 \PP(X_n\mid E_n)\le
 \exp\big(2\log n+(1-c|\log\gamma|A^\alpha)f_n\big)\le e^{-f_n}
\end{equation}
for $A$ sufficiently large. Since $n-|D_n|=O((\log n)^2)$,
the error in \eqref{eq:cost} is now
$O(h)=O(\exp((5/\alpha)(\log\log n)^2))=o(n)$.

\begin{samepage}
All upper bounds in Section~\ref{sec:positive} persist since
$t_I\le\gamma^{|I|}$. The estimates of Section~\ref{sec:memory}
apply unchanged. We emphasize that even with this decay the interaction has unbounded
range. Individual terms still act on arbitrarily many spins.
\par
\end{samepage}

\end{document}